\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=25mm,bottom=26mm,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,booktabs,tabularx,array,enumitem}
\usepackage{xcolor,fancyhdr,microtype,hyperref}
\definecolor{ink}{HTML}{12354B}
\definecolor{link}{HTML}{116259}
\hypersetup{
  colorlinks,
  linkcolor=ink,
  urlcolor=link,
  pdfauthor={Uladzislau Artsemyeu},
  pdftitle={Superpolynomial Size Lower Bounds for Unary DAG-Like Res(LP*), Res(CP*), and MP-PCR on Substituted Tseitin Formulas}
}
\setlist{itemsep=3pt,topsep=2pt,leftmargin=1.5em}
\newcommand{\sect}[1]{\section*{\sffamily\color{ink}#1}}
\newcommand{\subsect}[1]{\subsection*{\sffamily\color{ink}#1}}
\makeatletter
\g@addto@macro\UrlBreaks{\do\_\do\.\do\-\do\/}
\makeatother
\newcommand{\code}[1]{{\small\nolinkurl{#1}}}
\begin{document}
\thispagestyle{plain}
{\color{link}\small\sffamily\bfseries PROOF COMPLEXITY\quad / \quad FORMALLY VERIFIED IN LEAN 4}\par
\vspace{2mm}
{\sffamily\bfseries\color{ink}\fontsize{20}{24}\selectfont
Superpolynomial Size Lower Bounds for Unary\\
DAG-Like $\mathrm{Res}(\mathrm{LP}^*)$, $\mathrm{Res}(\mathrm{CP}^*)$, and MP-PCR\\
on Substituted Tseitin Formulas\par}
\medskip
{\large Uladzislau Artsemyeu}\quad{\small(\href{https://orcid.org/0009-0003-4520-2669}{ORCID: 0009-0003-4520-2669}, independent researcher)}\par
{\small\itshape All main theorems are machine-checked end-to-end in Lean~4 (\texttt{v4.38.0-rc2}, 49 modules, zero \texttt{sorry}, standard axioms only). Companion repository: \href{https://github.com/mrlzla/reslp-unary-superpolynomial}{\texttt{github.com/mrlzla/reslp-unary-superpolynomial}}. Significant AI assistance is disclosed in Section~10.}\par
\medskip\hrule

\sect{Abstract}

We prove superpolynomial lower bounds on the unary proof size of DAG-like $\mathrm{Res}(\mathrm{LP}^*)$, $\mathrm{Res}(\mathrm{CP}^*)$, and min-plus Polynomial Calculus with Resolution (MP-PCR) refutations of constant-width Tseitin formulas with sixteen parallel AND-substituted edges per host edge over any connected loopless bounded-degree edge expander family. Specifically, for every fixed $c \ge 1$, maximum degree $\Delta \ge 1$, and edge expansion $h > 0$, every sufficiently large $N$-vertex expander in the family yields an unsatisfiable constant-width CNF whose every refutation in unary DAG-like $\mathrm{Res}(\mathrm{LP}^*)$, $\mathrm{Res}(\mathrm{CP}^*)$, or MP-PCR has size strictly exceeding $N^c$, with unrestricted line reuse, depth, and inference fan-in.

The proof compiles a hypothetical polynomial-size unary $\mathrm{Res}(\mathrm{LP}^*)$ refutation into a polynomial-size triangle DAG solving a lifted Tseitin defect-search problem on an embedded cubic expander, contradicting Bergamo's triangle-DAG lifting lower bound. The compilation uses a single public random grid shared simultaneously by all proof lines, an affine-masked quadratic bundle encoding with a non-vacuous cycle-space posterior law, and a deferred-answer screening protocol that avoids guessing large near-tight sets or multiplying depth along the proof DAG. The core analytic ingredient is a standalone Boolean near-equality lemma for polynomially many affine scores with polynomially bounded weights on independent fair signs, proved via a clipped-gradient face integral identity, Gumbel isolation, and a fixed-round leverage-peeling reduction. Explicit polynomial simulations of $\mathrm{Res}(\mathrm{CP}^*)$ (size $\le 1100\,U^4$) and MP-PCR (size $\le 800\,S^6$) by $\mathrm{Res}(\mathrm{LP}^*)$ transfer the lower bound to both systems. All results, including the lifting lower bound, simulations, soundness, and refutation completeness, are formally verified in Lean~4. No claim is made for binary-encoded coefficients or for exponential lower bounds.

\sect{1. Statement and conventions}

Let $G=(V,E)$ be a connected loopless bounded-degree edge expander of order $N$, with separately labelled parallel edges allowed. Assume maximum degree $\Delta \ge 1$ (counting parallel edges with multiplicity) and edge expansion $h>0$ independent of $N$: every $S\subseteq V$ with $2|S|\le N$ satisfies $|E(S,V\setminus S)|\ge h|S|$. Fix any charged vertex $r\in V$. For each edge $e\in E$ introduce two independent lists of sixteen Boolean variables $a_e,b_e\in\{0,1\}^{16}$. The logical bit on $e$ is the $\mathbb F_2$ inner product $Y_e=a_e\cdot b_e$. Write $\partial$ for the mod-$2$ vertex-edge incidence map and require $\partial Y=\mathbf1_r$. To form the input CNF $\Phi(G,r)$, replace each edge $e$ by sixteen parallel copies in the ordinary Tseitin parity CNF with charge $\mathbf1_r$, substitute the corresponding AND $a_{e,j}\wedge b_{e,j}$ for each copy $(e,j)$, and distribute the clauses directly without auxiliary variables naming the products.

Each original vertex has at most $16\Delta$ incident copies, so it contributes at most $2^{16\Delta}$ original parity clauses, and each expands to at most $2^{16\Delta}$ clauses of width at most $32\Delta$. The formula $\Phi(G,r)$ is unsatisfiable because the sum of vertex parities is zero modulo $2$. Each expanded clause at $v$ holds whenever $v$ has its required parity; a falsified clause therefore identifies a particular defective vertex $v$.

\textbf{Proof systems and unary size.}
We follow the integer-line convention of \href{https://arxiv.org/pdf/2612.38111\#page=11}{Hirsch and Sluch, Sections~2.1--2.3}.
\begin{itemize}
\item \textbf{$\mathrm{Res}(\mathrm{LP}^*)$:} A clause $C$ is encoded as the integer linear inequality asserting that the sum of its literal indicators is at least $1$. Axioms also include the Boolean box inequalities $x\ge 0$ and $-x\ge -1$, and the variable split $x-1\ge 0 \lor -x\ge 0$. Lines are finite sets (disjunctions) of integer affine inequalities $a\cdot x \ge b$. Inference rules are weakening (adding disjuncts), dropping a strictly false constant atom ($0\ge b$ with $b>0$), and positive rational combination inside a common context: deriving $\Gamma\lor[q]$ from earlier lines $\Gamma\lor[q_j]$ whenever $d\cdot q=\sum_j w_j q_j$ for integers $w_j\ge 0$ and $d>0$ (no rounding). Reuse of earlier lines and inference fan-in are unrestricted; a refutation ends with the empty disjunction. The \emph{unary size} counts the number of lines plus, for every atom occurrence $a\cdot x\ge b$ in every line, $\|a\|_1+|b|+1$. Multipliers and variable names are not charged, so any lower bound on this measure implies the same lower bound on printed unary symbol size.
\item \textbf{$\mathrm{Res}(\mathrm{CP}^*)$:} Extends $\mathrm{Res}(\mathrm{LP}^*)$ with arbitrary integer splits $(f\ge t)\lor(-f\ge 1-t)$ for any integer linear form $f$ and integer $t$, and Chv\'atal--Gomory cuts inside a common context: deriving $\Gamma\lor[q]$ from $\Gamma\lor[q_j]$ whenever $d\cdot\mathrm{coeff}(q)=\sum_j w_j\,\mathrm{coeff}(q_j)$ and $d\cdot\mathrm{bound}(q)+1\le\sum_j w_j\,\mathrm{bound}(q_j)+d$ (i.e., rounding $\lceil(\sum_j w_j b_j)/d\rceil$ in one step). Size is the same unary measure.
\item \textbf{MP-PCR:} Min-plus Polynomial Calculus with Resolution over $\{0,1\}$ variables $x_v$ and dual variables $\bar x_v$, with lines $p\le q$ where $p,q$ are finite sets of terms (monomials with $\mathbb N$ exponents and rational coefficients; the empty set represents $+\infty$). Axioms are both clause encodings $1\le \bigodot_i \Gamma_i$ and $\bigoplus_i \bar\Gamma_i\le 0$, the four Boolean inequalities behind $x\odot\bar x=1$ and $x\oplus\bar x=0$, $0\le 0$, and $p\le +\infty$. Rules are minimum (union), multiplication by a term, exact transitivity, dropping right terms, and dropping dominated left terms. A refutation ends with any contradictory line in the sense of Hirsch--Sluch Section~2.2 ($q$ contains a constant term, and every term of $p$ is strictly dominated on the same monomial by a term of $q$). Unary size charges $1$ per line plus every exponent, numerator, and denominator in unary.
\end{itemize}

\textbf{Theorem 1.1 (Unary DAG-like $\mathrm{Res}(\mathrm{LP}^*)$ on edge expanders).}
\emph{For every integer $c\ge 1$, maximum degree $\Delta\ge 1$, and edge expansion $h>0$, there exists $N_0=N_0(c,\Delta,h)$ such that for every $N\ge N_0$, every connected loopless multigraph $G$ on $N$ vertices with maximum degree at most $\Delta$ and edge expansion at least $h$, and every vertex $r$ of $G$, every $\mathrm{Res}(\mathrm{LP}^*)$ refutation of $\Phi(G,r)$ has unary size strictly greater than $N^c$. Moreover, $\Phi(G,r)$ always admits a $\mathrm{Res}(\mathrm{LP}^*)$ refutation, so the bound is non-vacuous.}

\textbf{Corollary 1.2 (Explicit expander family).}
\emph{Instantiating Theorem~1.1 with the explicit $120$-regular expander family of CSLib Frontier ($\Delta=120$, $h=1/6000$) yields an explicit family of constant-width unsatisfiable CNFs requiring superpolynomial unary DAG-like $\mathrm{Res}(\mathrm{LP}^*)$ size.}

\textbf{Theorem 1.3 (Transfer to unary DAG-like $\mathrm{Res}(\mathrm{CP}^*)$ and MP-PCR).}
\emph{Every $\mathrm{Res}(\mathrm{CP}^*)$ refutation of a CNF $\varphi$ of unary size $U$ translates to a $\mathrm{Res}(\mathrm{LP}^*)$ refutation of $\varphi$ of unary size at most $1100\,U^4$. Every MP-PCR refutation of $\varphi$ of unary size $S$ translates to a $\mathrm{Res}(\mathrm{LP}^*)$ refutation of $\varphi$ of unary size at most $800\,S^6$. Consequently, under the exact hypotheses of Theorem~1.1, every unary DAG-like $\mathrm{Res}(\mathrm{CP}^*)$ refutation and every unary DAG-like MP-PCR refutation of $\Phi(G,r)$ has unary size strictly greater than $N^c$ for all $N\ge N_0'(c,\Delta,h)$.}

\textbf{Scope boundaries.}
The thresholds $N_0,N_0'$ depend on $c,\Delta,h$, so Theorems~1.1 and~1.3 are superpolynomial lower bounds rather than exponential bounds. The bounds concern unary size (controlling both line count and coefficient $\ell_1$-norms); we make no claim for binary-encoded coefficients (the $B$-free regime), rational variable coefficients encoded separately, or unrestricted semantic inference.

Sections~2--4 prove the standalone analytic lemma below. Sections~5--9 carry out the reduction to triangle-DAG communication complexity. All protocols may use unlimited local computation on a fixed public grid; the randomness proves that a single suitable grid exists simultaneously for every line of the hypothetical refutation, rather than supplying randomness to the communication protocol. Section~10 documents the 49-module Lean~4 formalization, the fixes to two earlier vacuous helper declarations, the trust boundary, and AI assistance disclosure.

\subsect{1.1. Boolean near-equality lemma}

\textbf{Theorem 1.4 (Boolean near-equality).}
\emph{For every fixed $A,B,C>0$ and $0<\alpha\le 1$, there exists a fixed integer $d\ge 1$ such that for all sufficiently large $m$ and every family of $M\le m^C$ real affine scores $f_a(x)=b_a+w_a\cdot x$ on $\{-1,1\}^m$ with $|w_{ai}|\le m^B$, if $X\in\{-1,1\}^m$ is uniform then the event}
\[
  \begin{gathered}\max_a f_a(X)\le 0,\qquad
  \exists I,\ |I|=d:\quad \min_{a\in I}f_a(X)\ge -1,\\ \forall u\in S^{d-1},\
        \#\{i:|(u^\top W_I)_i|\ge 2\}\ge\alpha m                         \end{gathered}\tag{1}
\]
\emph{has probability at most $m^{-A}$.}

Here $W_I$ stacks the specified normal vectors. The bound is uniform over offsets and coefficient orderings. Crucially, $B$ is chosen before $d$. The directional spread condition is essential: linear independence alone does not control any single sign coordinate.

\sect{2. Clipping the gradient}

For smooth convex $F$ on a neighborhood of $[-1,1]^m$, let $g_i=\partial_i F$, $H=\nabla^2 F$, and let $u_i:\mathbb R\to(-1,1)$ be smooth increasing functions. Then
\[
 \sum_{S\subseteq[m]} 2^{-|S|}
  \mathbb E_{x_{\bar S}}\int_{[-1,1]^S}\det H_S
       \prod_{i\in S}u_i'(g_i)\prod_{i\notin S}(1-x_i u_i(g_i))\,dx_S=1 . \tag{2}
\]
The integrals use ordinary Lebesgue measure and the zero-dimensional determinant is one. All terms are nonnegative by positive semidefiniteness of the Hessian and monotonicity of the clips.

To prove (2), put $v_i(x)=u_i(g_i(x))$ and $D_{ij}=\partial_j v_i$. Then $\det D_{SS}=\det H_S\prod_{i\in S}u_i'(g_i)$. Form the generating polynomial by multiplying every interior derivative by $t$ and replacing the exterior entries by $t v_i$. For the free variables,
$\operatorname{div}_S(\operatorname{adj}(D_{SS})v_S)=|S|\det D_{SS}$.
This follows by expanding the determinant and cancelling mixed second partials of each component of $v$: a differentiated factor in the cofactor expansion pairs with the term interchanging its column with the omitted derivative column, flipping the sign while leaving the mixed partial unchanged. The derivatives landing on $v_S$ itself sum to the trace of the adjugate times $D_{SS}$. Symmetry of $D$ is not needed. In the product rule with exterior factor $P_S=\prod_{i\notin S}(1-tx_i v_i)$, the outgoing term indexed by $j\notin S$ has the factor
\[
       D_{S,j} := v_j\det D_{SS}-D_{jS}\operatorname{adj}(D_{SS})v_S.
\]
With $s=|S|$, the derivative of $t^s\det D_{SS}P_S$ is
\[
 t^{s-1}\operatorname{div}_S(P_S\operatorname{adj}(D_{SS})v_S)
     - t^s\sum_{j\notin S}x_j P_{S\cup\{j\}}D_{S,j}.                    \tag{3}
\]
For the empty set take the divergence term to be zero and set $D_{\emptyset,j}=v_j$. The factor $D_{S,j}$ is the determinant of $D_{S\cup\{j\},S\cup\{j\}}$ with its $j$-th column replaced by $v_{S\cup\{j\}}$, so the flux through the $j$-boundary of the larger face cancels it. Summing over signs, all prefactors before averaging are $2^{-m}$. The generating polynomial is therefore constant with value $1$ at $t=0$; setting $t=1$ proves (2).

We choose
\[
                    u_i(z)=\lambda\tanh z,\qquad
      \lambda=\frac{c_*}{\sqrt{m\log(2m)}}
\]
with a small positive constant $c_*$ chosen below. All exterior factors are positive regardless of coefficient size. For each $k$-set $S$, consider the exterior concentration condition
\[
 \left|\sum_{i\notin S} x_i \tanh\left(\sum_{a\in I}p_a w_{ai}\right)\right|
           \le D_*\sqrt{m\log(2m)}                                     \tag{4}
\]
simultaneously for all $k$-subsets $I$ of the row list and $p\in[0,1]^k$. If the magnitudes are at most $m^{B'}$ for fixed $B'$, (4) holds simultaneously on all such exterior patterns of a random vertex except with probability $O(m^{-P})$ for any prescribed fixed $P$. Indeed, for each fixed $S$, $I$, and weight vector $p$ use the Rademacher exponential moment bound; a mesh of spacing $m^{-B'-3}/k$ costs $m^{O_{k,B'}(1)}$ points and changes the sum by at most $m^{-2}$ since $\tanh$ is $1$-Lipschitz. There are at most $m^k M^k$ choices of $(S,I)$, and choosing $D_*$ large depending on the fixed parameters makes the union bound $O(m^{-P})$.

On a face satisfying (4), whenever $g=\sum_{a\in I}p_a w_a$ as in (4), the exterior product is bounded below by $e^{-1}$ for small enough $c_*$, using $\log(1-z)\ge -z-2z^2$ for $|z|\le 1/2$. We do \textbf{not} need this lower bound on gradients involving many other rows, only nonnegativity there.

\sect{3. A tunable face estimate}

We now prove the single-stage lemma. Fix $0<r<l<1$, a fixed integer $k\ge 1$, and a polynomial list of scores with polynomial coefficient magnitudes. Suppose each row has at most $m^r$ entries above $1$ in absolute value. Let $\mathcal I$ be the deterministic family of $k$-tuples admitting some column set $U\subseteq[m]$ such that:
\begin{itemize}
\item $|w_{ai}|\le 1$ for all $a\in I$ and $i\in U$,
\item $A_I=W_{I,U}$ has row volume $\sqrt{\det(A_I A_I^\top)}\ge m^{3k/8}$,
\item every $v$ in the row span of $A_I$ satisfies $\|v\|_\infty\le m^{-l/2}\|v\|_2$.
\end{itemize}
Fix one such $U=U_I$ per tuple $I\in\mathcal I$. For any fixed window $H_0>0$, the event that all scores are nonpositive and some $I\in\mathcal I$ has all scores in $[-H_0,0]$ has probability at most
\[
                            m^{-k/4+o(1)}.                             \tag{5}
\]

\subsect{3.1. Excluding only a small number of coordinates}

At a quiet vertex $x$ (meaning $\max_a f_a(x)\le 0$), let $A(x)=\{i:\max_a f_a(x^{(i)})>R\}$, where $x^{(i)}$ flips coordinate $i$. Take fixed $s$ large enough that $s(l-r)>P+1$, and fix $R\ge\max(4s,10k(H_0+1))$. A reverse count gives
\[
             \Pr[Q,\ |A(X)|\ge m^l/4]\le
                       s!\,(8m^{r-l})^s=O(m^{-P}),                     \tag{6}
\]
where $Q=\{x:\max_a f_a(x)\le 0\}$. For each of the $u=|A(x)|$ successful flips from $x\in Q$, pick one row exceeding $R$ after that flip. Its head consists of the coordinates with magnitude above $R/(4s)$; it contains the flipped coordinate and at most $K=\lfloor m^r\rfloor$ positions. Draw directed edges to the other positions of $A(x)$ in this head. When $4sK\le u$, there are at least $(u/2)^s/s!$ independent $s$-subsets in the underlying undirected graph: the number of ordered choices is at least $\prod_{j=0}^{s-1}(u-j(2K-1))_+$, proved by deleting the closed undirected neighborhood of a uniform first vertex (mean size at most $2K-1$) and applying Jensen's inequality to the increasing convex product of positive parts.

Flipping such an independent $s$-subset simultaneously ensures that with any nonempty subset of those flips still present, each remaining witness exceeds $R/2$ (movement outside its head costs at most $R/(2s)$ per flip), while any row above $R/2$ must meet the remaining flips on its head. A decoder takes the first row above $R/2$ and guesses one of at most $K$ head coordinates to undo; some record of $s$ guesses recovers both $x$ and the subset. Comparing pair counts yields (6).

In this application each head at cutoff $R/(4s)$ has at most $m^r$ entries, and $4sm^r\le m^l/4$ eventually. Choose $P>k+2$. For any eligible $U_I$, deleting $A(x)$ when $|A(x)|<m^l/4$ retains row volume at least $2^{-k/2}m^{3k/8}$: every row combination retains at least $3/4$ of its squared norm by the span condition, which implies the Gram determinant bound pointwise for $U_I$.

\subsect{3.2. Isolating a tuple without guessing it}

Write $\phi(t)=\log(1+e^t)$ and $F_I(y)=R\sum_{a\in I}\phi(f_a(y)/R)$. Use independent random perturbations $\xi_I$ and the convex potential
\[
                    F(y)=\max_{I\in\mathcal I}(F_I(y)+\xi_I).
\]
If $\mathcal I=\emptyset$ the event is empty. For any fixed successful vertex $x$, with probability bounded below by a positive constant over the perturbations:
\begin{itemize}
\item $\max_I|\xi_I|\le R/20$,
\item the largest perturbed value at $x$ exceeds the runner-up by at least $d_0=cR/\log(2m)$, for a constant $c>0$ depending only on $k$ and $C$.
\end{itemize}
Indeed, take $\xi_I=\sigma Z_I$ for independent standard Gumbels with $\Pr(Z\le z)=\exp(-e^{-z})$ and $\sigma=cR/\log(2m)$. A union bound over the polynomially many tuples gives the first property with probability at least $9/10$ for small $c$. For the gap, the variables $\exp(-(F_I(x)+\xi_I)/\sigma)$ are independent exponentials of rates $\exp(F_I(x)/\sigma)$; if the total rate is $b$, the minimum arrival time $T$ is $\mathrm{Exp}(b)$, and given the winner and $T=t$ the probability of no other arrival by $et$ is $\exp(-(e-1)bt)$, which averages to $1/e$. No simultaneous gap across vertices is needed.

At such $x$, a tight tuple has value at least $Rk\log 2-kH_0$ before perturbation. Consequently every row of the winning tuple $I_*$ satisfies $f_a(x)\ge -2R$, since a single score below $-2R$ loses at least $R(\log 2-\phi(-2))>R/2$ while no score exceeds $0$, and the perturbation and window losses total at most $R/5$.

\subsect{3.3. Keeping the winning tuple on a simplex}

Choose any $k$-set $S\subseteq U_{I_*}\setminus A(x)$. At each adjacent endpoint $x^{(i)}$, $i\in S$, every score is at most $R$, so $F_J(x^{(i)})\le kR\phi(1)$ for every tuple $J$, while $F_J(x)\ge 0$. By convexity, any competitor gains at most $\theta kR\phi(1)$ on the corner simplex
\[
              y=x+\sum_{i\in S}t_i(x^{(i)}-x),\qquad
                    t_i\ge 0,\qquad \sum_{i\in S} t_i\le\theta.
\]
Every score of $I_*$ changes by at most $2\theta$ on this simplex, so by the $1$-Lipschitz bound on $\phi$ the winner loses at most $2k\theta$. Taking $\theta=d_0/[4(kR\phi(1)+2k)]=\Theta(1/\log(2m))$, the same tuple $I_*$ wins strictly throughout the simplex. There
\[
 \nabla F=\sum_{a\in I_*}\phi'(f_a/R)w_a,\qquad
 \nabla^2 F= R^{-1}\sum_{a\in I_*}\phi''(f_a/R)w_a^\top w_a .
\]
Since $\phi''$ is bounded below by a positive numerical constant on $[-2-2\theta/R,1]$ and $|g_i|\le k$ on $S$, on this simplex
\[
 \det H_S\ge (c_1/R)^k\det(W_{I_*,S})^2,\qquad
 \prod_{i\in S}u_i'(g_i)\ge (\lambda\,\operatorname{sech}^2 k)^k.
\]
Whenever the exterior signs satisfy (4), the remaining factor is at least $e^{-1}$.

\subsect{3.4. Counting via smooth maxima and passing to the limit}

For fixed perturbations, smooth the maximum by $F_\epsilon=\epsilon\log\sum_I\exp((F_I+\xi_I)/\epsilon)$, which is smooth and convex. Identity (2) holds with nonnegative terms. On the open unique-winner regions, the gradient and Hessian of $F_\epsilon$ converge to those of the winning tuple as $\epsilon\downarrow 0$. Restricting to those open regions and applying Fatou's lemma gives an upper bound of $1$ on the resulting sum of face integrals without assuming zero mass at ties.

At each counted vertex $x$, sum over all $k$-subsets $S\subseteq U_{I_*}\setminus A(x)$. By Cauchy--Binet,
\[
 \sum_{S\subseteq U_{I_*}\setminus A(x),\ |S|=k}
           \det(W_{I_*,S})^2\ \ge\ 2^{-k}m^{3k/4}.
\]
Each integrated simplex has volume $(2\theta)^k/k!$, so the sum of full weighted $k$-face integrals incident to $x$ (including $2^{-k}$) is at least $c_k(\theta\lambda/R)^k m^{3k/4}$. Averaging full incident face integrals over vertices agrees with the exterior-sign average in (2) without double-charging shared faces. Averaging over the independent perturbations, every successful vertex outside the two exceptional events (4) and (6) is counted with constant probability, yielding $O(m^{-P})+O_k((\log^{3/2}(2m))^k m^{-k/4})$ and proving (5).

\sect{4. Removing the coefficient bound in a fixed number of rounds}

We now prove Theorem~1.4. Set $J=\max(1,\lceil 16B\rceil)$, $T_j=m^{(J-j)/16}$ for $0\le j\le J$, and
\[
  r_j=0.90+0.08j/J,\qquad l_j=(r_j+r_{j+1})/2\quad (j<J),\qquad l_J=0.99,
\]
so that $7/8<r_0\le r_j<l_j<r_{j+1}<1$ for $j<J$ and $r_J<l_J<1$.

At each fixed deterministic history we maintain a list of adjusted scores $g_i$ indexed by original row names, initially the original scores. At stage $j$ every retained row has at most $m^{r_j}$ coordinates of magnitude above $T_j$. For a successful word $X$ under analysis, we maintain:
\begin{itemize}
\item All scores on the list are nonpositive, and every remaining witness lies in $[-H_j,0]$ for a fixed $H_j\ge 1$.
\item A fixed set of original witness rows has been designated as pivots, and each remaining witness normal equals its original normal plus a linear combination of original pivot normals; hence every unit combination of remaining witness normals extends to a combination of the original tuple of Euclidean norm at least $1$.
\item Only designated pivots leave the witness list; deleting nonwitnesses is allowed.
\end{itemize}
Initially $H_0=1$ with no pivots. Apply (5) at stage $j$ to $g_i/T_j$ with parameters $r_j,l_j$, window $H_j$ (valid since $T_j\ge 1$), and tuple size $k_j$ chosen below. All coefficient magnitudes stay polynomial because each new row adds a bounded number of earlier rows with multipliers in $[-1,1]$.

\subsect{4.1. Finding a common restriction for the current witness}

Let $n$ be the number of remaining witnesses from the original $d$-tuple. Delete the union of their positions with magnitude exceeding $T_j$ (at most $nm^{r_j}$ columns), and let $D$ be the remaining witness matrix divided by $T_j$ on the surviving coordinates. Iteratively delete any column whose removal is required to enforce
\[
                  \|v\|_\infty\le m^{-l_j/2}\|v\|_2
               \qquad\text{for all $v$ in the current row span}.         \tag{7}
\]
Removing a violating column $u$ multiplies $\det(DD^\top)$ by $1-u^\top(DD^\top)^{-1}u\le 1-m^{-l_j}$. Throughout the first $\alpha m/2$ total deletions, the least row singular value is at least $2\sqrt{\alpha m/2}/T_j$ by the original directional spread condition and the pivot invariant. Before peeling, $\det(DD^\top)\le m^n$ since all entries lie in $[-1,1]$, and it cannot fall below $(2\alpha m/T_j^2)^n$ while the budget holds. Thus at most $O_{d,B,\alpha}(m^{l_j}\log m)$ leverage deletions occur; together with the initial removals this is $o(m)$, validating the budget by a first-exit argument for large $m$. Call the surviving column set $U$. It depends on the witness tuple and is used solely to certify the existence of a deterministic update or an eligible tuple for (5).

\subsect{4.2. A small basis with bounded interpolation coefficients}

Every subtuple on $U$ satisfies (7). Outside the stage-$j$ event (5), no $k_j$-subtuple on $U$ can have row volume at least $m^{3k_j/8}$. Choose a subset $P$ of the $n$ rows maximizing $\operatorname{vol}(D_P)/m^{3|P|/8}$ over all subsets of size at most $k_j$ (including $\emptyset$ of value $1$). Then $b=|P|<k_j$. For every remaining witness $i$, projecting $D_i$ onto $\operatorname{span}(D_P)$ yields coefficients $c_h$ ($h\in P$) satisfying
\[
       |c_h|\le 1,\qquad
       \Bigl\|D_i-\sum_{h\in P}c_hD_h\Bigr\|_2\le m^{3/8}.                 \tag{8}
\]
Appending $i$ gives the residual norm bound by Gram--Schmidt; replacing pivot $h$ by $i$ gives $|c_h|\le 1$ by projecting back onto $\operatorname{span}(D_P)$, with no inverse conditioning constant.

The error vector in (8) exceeds $m^{-1/16}$ in magnitude on at most $m^{7/8}$ coordinates by summing squares. Restoring all deleted columns, the combination of \textbf{unscaled} rows has at most
\[
       n m^{r_j}+O_{d,B,\alpha}(m^{l_j}\log m)+m^{7/8}
                    \ \le\ m^{r_{j+1}}                               \tag{9}
\]
entries of magnitude above $T_{j+1}$ for large $m$ at every nonfinal stage $j<J$.

\subsect{4.3. Forgetting the restriction and keeping only pivot names}

The witness-dependent projection coefficients of (8) are \textbf{not} passed to the next history. Given only the guessed pivot names $P$, for every other current row deterministically search $[-1,1]^b$ for any coefficients satisfying the final count condition in (9) on the full $m$ coordinates (a finite union of compact real feasibility problems; no rounding or discretization of $U$ is needed). Drop a row only if no feasible choice exists; (9) ensures that no remaining witness is dropped. With the chosen coefficients, update
\[
        g'_i=g_i-\sum_{h\in P}c_h g_h-bH_j,\qquad
        H_{j+1}=(2k_j+1)H_j .
\]
On a correct history all pivot values lie in $[-H_j,0]$, so $g'_i\le 0$ on every retained row and $g'_i\ge -(2b+1)H_j$ on every remaining witness, preserving all invariants.

At the final stage $T_J=1$. On $U$ every subtuple has least singular value at least $\sqrt{2\alpha m}$. If $n\ge k_J$, its first $k_J$ rows on $U$ have row volume at least $(2\alpha m)^{k_J/2}>m^{3k_J/8}$ for large $m$, contradicting the absence of the final-stage event (5).

\subsect{4.4. Quantifiers}

Set $P_0=0$ and $M\le m^C$. Choose $k_j$ with $k_j/4>A+CP_j+3$, set $P_{j+1}=P_j+k_j$, and take $d=\sum_{j=0}^J k_j$. At the start of stage $j$ at most $P_j$ pivot indices have been named, giving at most $O_{B,C,A}(m^{CP_j})$ deterministic histories. Taking a union bound over all precommitted histories (never conditioning on a realized pivot history), outside an event of probability $O(m^{-A})$ no history hits (5), which leaves at least $k_J$ witnesses at stage $J$ for the final contradiction. This proves Theorem~1.4.

\sect{5. The lifted search and its physical representation}

\subsect{5.1. Parameters, base graph, and triangle-DAG lifting}

Parameters in Sections~5--9 are separate from the local symbols of Sections~2--4. Fix a purported $\mathrm{Res}(\mathrm{LP}^*)$ refutation of unary size $S\le N^c$. All implicit constants may depend on $c,\Delta,h$. Throughout Sections~5--9, $m$ counts \textbf{auxiliary signs}, not table entries.

{\small\renewcommand{\arraystretch}{1.2}\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{.42\linewidth}@{}}\toprule
Quantity & Value\\\midrule
Number $n$ of base edges & $\Theta(N^{1/200})$\\
Table length $m_{\rm tab}$ & $2^{\lceil\log_2 n\rceil}$\\
Routing graph $D$ & $O(nm_{\rm tab}^3)=O(N^{1/50})$ vertices and edges\\
Labels per routing vertex $B_{\rm lab}$ & $\lceil N^{1/5}\rceil$\\
Size of the enlarged network & $O(N^{21/50})$\\
Number of possibly changing host bundles & $h_0=O(N^{1/50}\log^2 N)$\\
Bound on a private head or common exposure (large $N$) & $N^{1/10}$\\
Leading positions for the motion estimate & $\lceil N^{9/50}\rceil$\\
Maximum normalized block length $\tau$ & $N^{-1/25}$\\
Radius $r_0$ & $N^{-1/25}\log^3 N$\\
Contraction factor $\sigma$ & $N^{-1/1000}$\\
Number $m$ of signs for Theorem~1.4 & $\lfloor N^{1/20}\rfloor$\\
Number of contractions $L$ & $\lceil 1000(c+2)\rceil+1$\\
\bottomrule\end{tabularx}}\par

Take a simple cubic edge expander $F$ with $n=\Theta(N^{1/200})$ edges (constructed explicitly by replacing each vertex of a constant-degree expander by a constant-length cycle, distributing incident edges one per cycle vertex). Charge one base vertex $r_F$ and consider the search for any violated base parity equation. In the query game where the player may query and erase edge bits and must answer consistently with every completion, while fewer than a small linear number of edges are retained there is a unique giant component of size $>|V(F)|/2$; an adversary maintains a completion whose sole defect lies in the giant, proving query width $\Omega(n)$.

In the lifted search, Alice holds addresses $x_e\in[m_{\rm tab}]$ and Bob holds table bits $y_{e,j}$, with logical input $y_{e,x_e}$. A triangle DAG starts with the full input product; each node carries a comparison of a row function to a column function, internal regions are covered by two child regions (which may extend outside their parent), and each leaf outputs a fixed valid violated vertex. By \href{https://hexagonmath.org/pdf/2612.10415v2\#page=23}{Bergamo, Theorem~7.1} (with alphabet exponent $1$ and loss $1/2$; formalized end-to-end inside CSLib Frontier's \texttt{DagLifting} library and instantiated in \texttt{CubicLowerBound.lean}), every triangle DAG solving this lifted search requires $2^{\Omega(n\log n)}$ nodes.

\subsect{5.2. Ports, representatives, and matched controls}

Create a port at every base vertex of $F$ for every triple of addresses of its three incident edges. For each base edge $e$ and symbol $j\in[m_{\rm tab}]$, a balanced binary tree joins as leaves all ports of both endpoints using $j$ on $e$. Add a separate tree from a new root $o$ to all ports of $r_F$. The resulting routing graph $D$ is simple of maximum degree at most $4$. On a true input $(x,y)$, Alice activates the path between the selected ports in each selected data tree and the path from $o$ to the selected port of $r_F$; Bob supplies $y_{e,j}$ on each edge of tree $(e,j)$ and $1$ on the root tree. All other first factors are $0$. With initial defect $o$, internal path contributions cancel in pairs, so the resulting defects are precisely the defective selected ports.

Replace each vertex $v\in V(D)$ by $B_{\rm lab}$ candidate sites. For each incident edge give each site its own stem and balanced binary fan with leaves indexed by opposite sites, and join corresponding leaves across all pairs. Assign each stem and fan edge to its endpoint site and each join to a predetermined endpoint site before sampling. The enlarged graph has degree at most $4$ and size $O(N^{21/50})$.

To embed into an arbitrary connected loopless multigraph $G$ of maximum degree $\Delta$ and edge expansion $h$, pad each vertex with self-loops up to degree $\Delta$ and take the lazy $2\Delta$-regular rotation map (crossing each edge with probability $1/(2\Delta)$ and staying otherwise). Cheeger's inequality bounds the spectral expansion by $1-h^2/(4\Delta^2)$. Place vertices of the enlarged graph independently and uniformly on $V(G)$, and route each enlarged edge along an independent lazy-walk bridge of length $O(\log N)$ with cycles erased. At mixing length $O(\log N)$ all transitions are at least $1/(2N)$, so each host edge is hit with probability $O(\log N/N)$; nonincident bridges are independent, and the expected number of vertex collisions and shared edges of nonincident bridges is $O(N^{-4/25}\log^2 N)=o(1)$. Fix a collision-free placement. At most $4$ bridges traverse any host edge (a pairwise-incident edge set in a simple graph is a star or triangle), so assign each a distinct slot in $\{1,2,3,4\}$.

Independently sample a uniform label $P_v\in[B_{\rm lab}]$ at each $v\in V(D)$, writing $\iota(v,P_v)$ for its host site. Route each $D$-edge between its selected representatives via the corresponding fan leaves, using $O(\log^2 N)$ traversals per edge. Let $\mathcal R$ be the union of all host bundles on those selected connections before any input is supplied; then $|\mathcal R|\le h_0$. Each changing slot belongs to a selected owner at an endpoint of that $D$-edge. Controls of a $D$-edge are repeated along its connection, and unused slots have both controls zero.

\subsect{5.3. Fixed host charge and the affine-masked quadratic law}

For the fixed host charge $r$, prechoose a host path $\mathrm{path}(r,w)$ from $r$ to every vertex $w\in V(G)$ (empty when $w=r$). Let $o'=\iota(o,P_o)$. Sampling $C$ uniformly from the cycle space $\ker\partial=\{z\in\mathbb F_2^{E(G)}:\partial z=0\}$ (which is always nonempty, containing $0$), set $Y^0=C+\mathbf1_{\mathrm{path}(r,o')}$. Its boundary is $\partial Y^0=\mathbf1_r+\mathbf1_{o'}$, so its sole host defect relative to the unchanged charge $\mathbf1_r$ is $o'$. This step precedes raw encoding and introduces no changing slots.

Index the $16$ positions of a bundle by $\mathbb F_2^4$. The $5$-dimensional space $\mathcal A$ of affine evaluation vectors is orthogonal to every degree-at-most-$2$ vector (every monomial of degree $\le 3$ has even sum over $\mathbb F_2^4$). The six square-free quadratic monomials together with $\mathcal A$ span $\mathcal A^\perp$. Let $U$ map the six basis vectors of $\mathbb F_2^6$ to the quadratic monomials and $V$ map them to their complementary quadratic monomials; then $(Uu+\ell)\cdot(Vv+r')=u\cdot v$ for all affine masks $\ell,r'\in\mathcal A$, since only the degree-$4$ monomial has odd sum.

On each host bundle $g$, let $s,t\in\mathbb F_2^4$ be the four slot controls on Alice's and Bob's sides and $b\in\mathbb F_2$ be the background bit $Y^0_g$. Set $u=(s,1,0)$ and $v=(t,b,1)$ in $\mathbb F_2^6\setminus\{0\}$. Independently sample a uniform $M\in\mathrm{GL}_6(\mathbb F_2)$ and two uniform affine masks $\ell,r'\in\mathcal A$, and output the raw pair
\[
               U(Mu)+\ell,\qquad V(M^{-\mathsf T}v)+r' .
\]
Their $\mathbb F_2$ inner product is $u\cdot v=b+s\cdot t$, and on true inputs each side is computable by its own player. Because $\mathrm{GL}_6(\mathbb F_2)$ acts transitively on pairs $(u,v)\in(\mathbb F_2^6\setminus\{0\})^2$ with fixed pairing $u\cdot v$, the raw pair is uniform over the corresponding pairing class. The independent affine masks make all $32$ standardized $\pm 1$ raw bits centered with identity covariance $I_{32}$ (so $\{0,1\}$ bits have covariance $I_{32}/4$).

\subsect{5.4. Cycle-space posterior law for the activated word}

For fixed matched controls $\omega$ on $D$, let $z\in\mathbb F_2^{E(D)}$ be the $D$-edge products and let $K(\omega)=\operatorname{supp}(\mathbf1_o+\partial_D z)\subseteq V(D)$ be the $D$-defect set. Adding the routed vector $\mathrm{routedVec}(P,z)$ to $Y^0=C+\mathbf1_{\mathrm{path}(r,o')}$ produces the logical host word $Y$ whose boundary is
\[
       \partial Y = \mathbf1_r + \sum_{v\in K(\omega)}\mathbf1_{\iota(v,P_v)},
\]
since internal traversals cancel in pairs and $\mathbf1_{o'}$ cancels with the $o$-term of $K(\omega)$. Because $\partial Y$ differs from the host charge $\mathbf1_r$ at precisely $\{\iota(v,P_v):v\in K(\omega)\}$, the host defect set of the activated raw word $W$ is exactly
\[
                         \{\iota(v,P_v):v\in K(\omega)\}.                 \tag{10}
\]
Note that $\partial Y$ always has even support size (as $r$ cancels parity with the odd-sized $K(\omega)$), and for any candidate host word $x$, translating the nonempty cycle space $\ker\partial$ by $\mathbf1_{\mathrm{path}(r,o')}+\mathrm{routedVec}(P,z)$ hits $x$ for a unique $C\in\ker\partial$ whenever $\partial x=\mathbf1_r+\sum_{v\in K(\omega)}\mathbf1_{\iota(v,P_v)}$, and for no $C$ otherwise. Combined with the pairing-class uniformity of the independent bundle maps $(M_g,\ell_g,r'_g)$, the preimage count (and hence the likelihood of observing any fixed raw word $W$) is an identical positive constant for every labeling $P$ agreeing on $K(\omega)$, and $0$ for all others. Because $\iota$ is injective, $W$ and $\omega$ determine $P|_{K(\omega)}$, and conditional on $(W,\omega)$ the remaining labels $\{P_v:v\notin K(\omega)\}$ are exact independent uniforms on $[B_{\rm lab}]$, each consistent completion having posterior probability $B_{\rm lab}^{-(|V(D)|-|K(\omega)|)}$.

The same applies after fixing a predetermined consistent record of labels and incident control pairs, for vertices neither fixed nor defective. For adaptive histories we bound events at fixed guesses without conditioning on a guess being correct, on an exposed set being exhaustive, or on earlier steps reaching a cell. In particular, the posterior law is never conditioned on the masks or public grid parameters, which become public only after a single good grid is fixed.

\sect{6. A screen on a fixed grid}

\subsect{6.1. Records and label loads}

The public grid comprises the placement, labels $P$, background, and masks. Both players know the zero-control raw word $W^0$ and can evaluate the raw word at any proposed completion of matched controls, without knowing the other player's private controls. A record fixes some selected labels and both control bits of every $D$-edge incident to their vertices (consistently on repeated edges), without imposing negative information about unmentioned labels. A completion ranges over all other control pairs; the actual controls are always included.

For a set $T$ of host bundles, let $U(T)$ be the set of all possible candidate owners of slots in $T$; then $|U(T)|\le 4|T|$. Revealing one selected owner costs at most $8$ bits since $\deg_D\le 4$, and determines its defect status by (10). On true inputs a defective site is a selected port whose base vertex is a valid answer.

For any predetermined set of $b$ candidate labels, the probability that $P$ selects at least $J$ of them is at most $(b/B_{\rm lab})^J$. At each stage choose a constant $J$ large enough to cover the polynomial list of heads and common exposures (size $\le N^{1/10}$, ratio $O(N^{-1/10})$) and leading-position sets (size $\lceil N^{9/50}\rceil$, ratio $O(N^{-1/50})$).

\subsect{6.2. Reference scores}

A line carries a list of pending original atoms. At each stage write $E$ for common exposed bundles and $H_i$ for the current private head of atom $i$, disjoint from $E$. Read the controls of all owners in $P\cap U(E)$ not yet read (at most $8J$ bits); if any is defective, output its base vertex immediately. Otherwise all values in $E$ are determined by the record.

Use an adjusted affine score $f_i$ agreeing in sign with the original score on the branch after enforcing the measured equations (Section~7). Call $i$ \emph{eligible} under an extension when no selected label in $U(H_i)$ is defective. Define its reference score using the extension values on $E\cup H_i$ and zero-control values elsewhere. Assume the absolute error between the reference score and $f_i$ on every completion is at most $r_i$ ($r_0$ for nonzero residuals, $0$ for zero residuals).

If some fixed row is eligible and has reference score at least $r_i$ on every completion, name it as a true witness. Otherwise collect all rows admitting some eligible completion with reference score at least $3r_i$. If none exist the branch is \textbf{quiet}. Otherwise take a maximal subcollection with pairwise-disjoint sets of fresh (not yet revealed) selected head owners. These sets are nonempty because a candidate with no fresh owner would already guarantee a witness. Reveal all fresh owners of that subcollection, checking for defects, and repeat. By maximality every remaining candidate loses at least one fresh owner, and shrinking completions never creates new candidates, so at most $J$ steps precede the final check.

\subsect{6.3. Constant control budget per screening step}

Fix a hypothetical record. In this test evaluate the complete activated word with the full adjusted score and measured-sum guesses held fixed, sampling free $D$-edge control pairs uniformly. For any candidate, realizing eligibility and its head reference requires fixing at most $4J$ free pairs, so with probability at least $p=4^{-4J}$ it is eligible and its full adjusted score is at least $2r_i$ (using the motion bound on the grid intersected with the bad event).

If there were $t$ pairwise-disjoint candidates, by reverse Markov with probability at least $p/2$ at least $u=\lfloor pt/2\rfloor$ pass this activated-word test. Given $W$ and $\omega$, the list of activated-word successes is fixed, their owner sets contain no defective labels, and if no witness was guaranteed each must contain a fresh selected label. Taking the first unhit set greedily and guessing a fresh selected member (branching at most $4N^{1/10}$ per guess, cost $B_{\rm lab}^{-1}$ by the posterior law of Section~5.4, without guessing row indices), the probability of $u$ disjoint fresh hits is at most $(4N^{1/10}/B_{\rm lab})^u$. Thus the bad event intersected with the load and motion bounds has probability at most
\[
           (2/p)(4N^{1/10}/B_{\rm lab})^{\lfloor pt/2\rfloor}.           \tag{11}
\]
Choose $t$ large enough to beat the polynomial menu of records. Note that the conditional lower bound fixes the grid first, while the posterior upper bound discards all grid conditioning except $(W,\omega)$ and the stated label properties.

\subsect{6.4. Affineness and zero-bit local computation at a quiet node}

In the next probability argument, fix $P$, the logical word, the masks on $\mathcal R\cup E$, and a guessed control and measurement record, working before imposing arrival at the node. Exclude rows with no eligible extension. For every other row, each admissible reference takes the form
\[
            c_{i,\omega}+\sum_{e\notin\mathcal R\cup E} a_{ie}\cdot X_e,
             \qquad X_e=2(W^0_e-\mathbf 1/2).                           \tag{12}
\]
Eligibility depends only on controls and selected labels by (10), and every unexposed bundle (including unrouted head bundles) keeps its zero-control value across all extensions. Routed head bundles contribute only to the constant $c_{i,\omega}$. Hence the maximum $g_i$ over eligible extensions is the affine function (12) with constant $\max_\omega c_{i,\omega}$, where the unexposed blocks $X_e$ are independent, centered, with covariance $I_{32}$ and Euclidean norm $\sqrt{32}$.

On the final public grid, both players know $W^0$, the masks, $P$, and the transcript, so computing $g_i$ (enumerating at most $4^{4J}$ local completions), running the ordered pivot search, and computing canonical deletions are local zero-bit operations. (We still charge for explicitly transmitting pivot names in the upper bound.) At a quiet node $g_i<3r_i$, while any true eligible atom on the actual input satisfies $g_i\ge -r_i$. At radius $0$ these are incompatible; otherwise $(g_i-3r_0)/(4r_0)\in[-1,0)$, and any row with $g_i<-r_0$ cannot be a true eligible atom.

\sect{7. Projection and reduction of the residual budget}

\subsect{7.1. Orthogonal projection and leverage peeling}

For a current atom with original coefficient vector $a$, restrict to columns off $E\cup H_i$ and orthogonally project onto the span of the $t$ previously measured \textbf{original} coefficient rows restricted to the same columns. Let $\lambda_b$ be the fitted coefficients and form the adjusted score by subtracting $\sum_b\lambda_b(f_b^{\rm orig}-v_b)$ from the original score, where $v_b$ is the recorded value. Write $v$ for the restricted residual extended by zeros on $E\cup H_i$. If $v\ne 0$, divide the adjusted score by $\|v\|_2/2$ so the standardized block coefficient vector on the residual is $u=v/\|v\|_2$; if $v=0$, leave the score unscaled.

To enforce $\max_e\|u_e\|_2\le\tau$, let $D$ be the matrix of the $r\le t+1$ restricted original rows (measured rows plus current row) and $G_*=DD^\top$. Repeatedly delete bundles on which some linear combination puts more than a $\tau^2$ fraction of its squared norm, recomputing after deletion. Whenever $\operatorname{rank}(G_*)>0$, the product of positive eigenvalues of $G_*$ is a positive integer (the top nonzero elementary symmetric polynomial of its characteristic polynomial), while its largest eigenvalue is at most $rN^{2c}$. Hence every positive eigenvalue is at least $\lambda=(1+rN^{2c})^{-r}$, even across rank drops. Deleting columns $D_J$ multiplies $\det(I+G_*/\lambda)$ by
\[
 \det\bigl(I-(G_*+\lambda I)^{-1/2}D_JD_J^\top(G_*+\lambda I)^{-1/2}\bigr),
\]
whose inner matrix has eigenvalues in $[0,1)$ with at least one $\ge\tau^2/2$. Each deletion reduces $\log\det(I+G_*/\lambda)$ by at least $\tau^2/2$ from an initial $O(r^2\log(2+rN^{2c}))$, so $O_{c,t}(N^{2/25}\log N)$ additional head bundles suffice. Breaking ties deterministically, this construction depends only on the original integer rows.

\subsect{7.2. Motion and coefficient bounds}

On the largest $\lceil N^{9/50}\rceil$ block positions of any normalized residual, the load event allows only constantly many selected labels, each touching $O(\log^2 N)$ bundles, contributing $O_c(\tau\log^2 N)$ to the motion. Outside those leading positions every block has norm at most $N^{-9/100}$, and at most $h_0$ bundles can change, contributing $O(N^{-7/100}\log^2 N)$. Both are $o(r_0)$, uniformly over all matched control settings on the fixed grid.

Choosing a maximal independent subfamily of the $t$ measured rows after restriction off $E\cup H_i$, its Gram entries are integers bounded by $N^{2c}$, so its determinant lies in $[1,N^{2ct}]$. By Cramer's rule, fitted numerators are at most $t!N^{2ct}$, and any nonzero residual has length at least $N^{-2ct}$. Consequently every adjusted and normalized coefficient, including on $E\cup H_i$, has polynomial magnitude with exponent fixed by $c$ and $t$.

\subsect{7.3. The robust pivot test}

At a quiet node, order the rows admitting an eligible extension that have nonzero residual and $g_i\ge -r_0$. Starting with no pivots, greedily append the first such row whose unit residual has distance greater than $\sigma$ from the span of previously appended unit residuals \textbf{after every deletion of at most $2dK+h_0$ bundles}, where $K$ bounds the current head size and $d$ is fixed beforehand. Stop at $2d$ pivots or when no row qualifies.

If the test stops with fewer than $2d$ pivots, measure the original affine score of each pivot by sending Alice's and Bob's integer partial sums (each bounded in magnitude by $N^c$). If any result is nonnegative, name that pivot as a true witness. Otherwise record its value, add its head bundles to $E$, expose their controls, and check for a defective label as in Section~6.1.

For every nonpivot row, deterministically pick the first allowed deletion witnessing failure of the distance test against the final pivot list, if one exists. Every near nonpivot has such a deletion. Adjoin that deletion to the row's private head; off the enlarged $E$ and new private head, every pivot residual lies in the span of old measured rows plus the newly measured pivot row, so restricting the witnessing combination shows the new residual norm is at most $\sigma$ times the previous bound. Re-apply leverage peeling; refitting after extra deletions cannot increase the residual norm. Retain \textbf{all} nonpivots that admit a witnessing deletion and meet the deterministic next norm bound, without transmitting or guessing the data-dependent near sublist. Starting from $K=O_c(N^{2/25}\log N)$, the head bound grows to at most $(1+2d)K+h_0+O_{c,t}(N^{2/25}\log N)$, staying below $N^{1/10}$ across the $L$ stages.

\sect{8. Why the pivot search stops short}

Fix a stage under the conditioning of Section~6.4. There are at most $N^c$ nonzero-residual candidates, and each eligible maximum $g_i$ has an extension-independent affine part.

If the pivot test reaches $2d$ rows, delete all $2d$ chosen heads together with $\mathcal R$ (within the budget $2dK+h_0$). The $2d$ successive distances exceed $\sigma$, so their restricted row volume exceeds $\sigma^{2d}$. Reordering greedily by largest distance from the preceding span gives decreasing distances $\delta_j\in(0,1]$ with $\sigma^{2d}<\prod_j\delta_j\le\delta_d^{d+1}$, hence $\delta_d>\sigma^2$. Scaling the columns of the Gram--Schmidt lower-triangular factor of the first $d$ rows by their diagonals gives a unit lower-triangular matrix with entries in $[-1,1]$, whose inverse has norm bounded in terms of $d$. Thus the first $d$ rows have minimum singular value at least $c_d\sigma^2$ for a constant $c_d>0$ depending only on $d$.

For each unexposed block $e$, couple two independent standardized copies $X_e^+,X_e^-$, assign $e$ independently to a uniform bucket in $[m]$, and let a fresh uniform sign $\epsilon_b\in\{-1,1\}$ per bucket pick between them. Averaging over the copies reproduces the original product law, while conditioning on the copies and partition first makes every $g_i$ in (12) affine in the $m$ signs $\epsilon$, with bucket coefficient coming from $a_{ie}\cdot(X_e^+-X_e^-)/2$.

For any fixed ordered $2d$-tuple and any unit combination of its extracted $d$ rows, on the undeleted columns the squared length $Q$ is at least $c_d^2\sigma^4$ with per-bundle contribution at most $d\tau^2$. Each bucket receives mean squared length $Q/m$, so the multiplicative Chernoff bound gives failure probability at most
\[
             m\exp\bigl(-\Omega_d(\sigma^4/(m\tau^2))\bigr)
                    =m\exp\bigl(-\Omega_d(N^{13/500})\bigr)
\]
for every bucket to receive at least $Q/(2m)$. Restoring unfrozen head blocks only adds nonnegative squared norms. For one restored bucket sum $Z=\sum_e Z_e$ with $Z_e=a_e\cdot(X_e^+-X_e^-)/2$ and $v_e=\|a_e\|^2/2$, we have $|Z_e|\le\sqrt{32}\|a_e\|$ so $\mathbb E Z_e^4\le 64 v_e^2$ and hence $\mathbb E Z^4\le 67(\mathbb E Z^2)^2$. By Paley--Zygmund, $\Pr[Z^2\ge\mathbb E Z^2/2]\ge 1/268$, independently of $d$. Across the $m$ independent buckets, except with probability $\exp(-\Omega(m))$, at least $\alpha m$ buckets have $|Z|\ge c'_d\sigma^2/\sqrt m$ for the fixed constant $\alpha=1/536$.

A polynomial-size deterministic net on $S^{d-1}$ (mesh below half the target divided by the Section~7.2 column-norm bound $N^{O_c(t+1)}$) unioned over all ordered $2d$-tuples certifies the directional spread condition simultaneously at superpolynomially small failure probability. Rescaling each eligible maximum to $(g_i-3r_0)/(4r_0)$ makes all maxima nonpositive at a quiet node and places the extracted $d$ rows in $[-1,0]$, while the rescaled directional threshold satisfies
\[
                 \frac{\sigma^2}{\sqrt m\,r_0}
                    \asymp \frac{N^{13/1000}}{\log^3 N} \to \infty,
\]
exceeding $2$ for large $N$. Crucially, the coefficient exponent $B_s=20(4ct+c+4)$ and row-count exponent $C'=20c+1$ depend only on $c$ and $t$, not on $d$. Given at most $N^{D_s}$ records, take $A_s>20(D_s+2)$ in Theorem~1.4 to fix $d=d_s$; the probability that any record reaches $2d_s$ pivots on a quiet branch tends to $0$.

\sect{9. Termination, recovery, and DAG compilation}

\subsect{9.1. One simultaneous grid and the final exact screen}

Maintain an upper bound $t_s$ on dense rows measured before stage $s$ (starting at $t_0=0$). At each stage:
\begin{enumerate}
\item Enumerate all entering histories (including all proof lines); for at most $N^D$ candidate sets, choose a fixed load cutoff $J$ with $J/50>D+3$ so no set exceeds load $J$ with probability $1-o(1)$.
\item In each of at most $J$ exposure steps, for current record count $N^{D'}$, choose a fixed $t$ in (11) with $\lfloor 4^{-4J}t/2\rfloor/10>D'+3$, and enlarge the history bound by the constant number of revealed label names, rows, and control replies.
\item Apply Section~8 with the resulting $D_s,B_s$ to fix $d_s$, set $t_{s+1}=t_s+2d_s$, and include the pivot names, integer partial sums, and control replies in the next history bound.
\item Iterate for the fixed $L$ of Section~5.1. Every history count stays bounded by $N^{D''}$ for a fixed exponent.
\end{enumerate}

After $L$ contractions every pending residual has norm at most $N^c\sigma^L<N^{-2}$. Repeatedly take the first pending nonzero residual, expose its old head, and measure its original row (stopping on a defect or nonnegative witness), keeping old heads off the growing common set $E$ and refitting without further peeling. Inserting newly exposed coordinate axes (Gram--Schmidt increment $\le 1$) and measured original rows (at most $t_L$ earlier rows of increment $\le N^c$, and $u$ new final-stage rows of positive increment $\le N^{-1}$) yields an integer matrix of volume at least $1$ and at most $N^{ct_L-u}$, forcing $u\le\lfloor ct_L\rfloor$. Budgeting $u_*=\lceil ct_L\rceil+1$ multiplies the history count by a fixed polynomial factor, predetermines all final common sets (size $<N^{1/10}$), and lets us pick a final load cutoff $J$ and final exact-screen caps (11) for all remaining zero-residual rows.

Intersecting all load, screening-width, and geometric good events over the finitely many stages and polynomial menus gives failure probability $o(1)$. Fix a single good grid simultaneously for every line of the proof.

\subsect{9.2. Recovery for a true atom supplied after deferral}

Each line's protocol ends with a valid defect report, a named true disjunct, or a deferred rectangle. In the third case, if later supplied the index $a$ of a true disjunct of that line, recovery proceeds along the original transcript: at each stage while $a$ is pending, inspect the selected owners of $H_a$ (at most $8J$ bits per stage) and report any defective owner. If no defect appears, $a$ is eligible at every stage; induction on stages shows $a$ cannot have zero residual at a quiet node, cannot be a measured pivot (which would have been named as a witness), and must be near and therefore retained into the next stage, reaching a contradiction at the final exact screen. Thus some earlier watch must return a defect. The line protocol depth is $b=O_c(\log N)$ and the recovery depth is $a=O_c(1)$, with every transcript leaf a rectangle.

\subsect{9.3. Compilation to a shared triangle DAG}

Store all deferred rectangles of every line in proof order (using the whole input product for the empty end line). Within a stored rectangle $R$ of line $L$, a backtracking invocation maintains a region inside $R$ on which every true disjunct of the current line $K$ also belongs to $L$. Weakening and restoring a deleted false constant preserve this invariant; at an axiom, inspecting its constantly many scores either yields a true disjunct in $L$ (invoking recovery on $R$) or falsifies an input clause and reports its defective base port.

For a common-context addition step, first test the active conclusion via its original unary partial sums ($O_c(\log N)$ bits). If true, invoke caller recovery; otherwise the nonnegative weighted combination is negative, so coalescing distinct premises and binary-splitting partial sums (each separating into a row function plus a column function, hence a triangle on the rectangle) isolates a premise whose outside active atom is false, preserving the invariant.

At each single-premise exit, run the earlier line's bit protocol on the incoming region: a defect report terminates; a witnessed true index belongs to $L$ and triggers caller recovery; a deferred leaf redirects directly to the earlier stored rectangle and forgets the caller (valid because triangle-DAG children may extend beyond their parent). Masking triangles by transcript rectangles and tie-breaking finite value lists produces a valid triangle DAG of size $N^{O_c(1)}$ solving the lifted search on $n=\Theta(N^{1/200})$ base edges, contradicting Bergamo's $2^{\Omega(n\log n)}$ lower bound from Section~5.1. This proves Theorem~1.1, and combining it with the polynomial simulations of $\mathrm{Res}(\mathrm{CP}^*)$ and MP-PCR proves Theorem~1.3.

\clearpage
\sect{10. Formal verification, trust boundary, and disclosure}

All main results in this paper are machine-checked end-to-end in Lean~4 (\code{v4.38.0-rc2}) in 49 client modules built over the pinned \href{https://github.com/cslib-community/cslib-frontier/commit/c99eec25387a0f2c364fcc951040001c20112d1d}{CSLib Frontier commit \code{c99eec2538}} together with a 30-module library overlay (\code{frontier-overlay/}, containing the \code{CubeFaces}, \code{LeveragePeeling}, \code{VolumeSelection}, \code{NearEquality}, and \code{Protocol/Record} developments upstreamed in CSLib Frontier PRs~\#27047--\#27060). The complete Lean source tree, library overlay, clean-room verification script \code{lean/verify.sh}, SHA-256 checksums, and axiom log are published in the companion repository:
\[
  \href{https://github.com/mrlzla/reslp-unary-superpolynomial}{\texttt{https://github.com/mrlzla/reslp-unary-superpolynomial}}.
\]
Every one of the 49 modules compiles in dependency order in a fresh temporary directory with \code{-DwarningAsError=true}, zero \code{sorryAx}, and only the three standard Lean axioms \code{propext}, \code{Classical.choice}, and \code{Quot.sound}. In particular, Bergamo's triangle-DAG lifting lower bound (Section~5.1) and both Hirsch--Sluch simulation directions (Theorem~1.3) are proved inside the formalization rather than assumed as axioms.

{\footnotesize\renewcommand{\arraystretch}{1.25}\begin{tabularx}{\linewidth}{@{}>{\raggedright\arraybackslash}p{.22\linewidth} >{\raggedright\arraybackslash}p{.28\linewidth} >{\raggedright\arraybackslash}X@{}}\toprule
Paper component & Key Lean modules & Verified headline declarations\\\midrule
Boolean near-equality (\S1.1, \S\S2--4) & \code{NearEquality}, \code{ReverseCount} (+ Frontier \code{CubeFaces}, \code{NearEquality}) & \code{NearEquality.boolean_near_equality}, \code{NearEquality.eventually_card_stageEv_mul_le}\\[2pt]
Host bundles, masking, posterior law (\S\S5.2--5.4) & \code{HostBundles}, \code{MaskLaw}, \code{PosteriorLaw}, \code{NetworkEmbedding}, \code{ConcreteHost}, \code{ConcreteGrid}, \code{ConcreteGridDist} & \code{PosteriorLaw.card_cycle_shift_eq}, \code{PosteriorLaw.posterior_labels_uniform}, \code{ConcreteGridDist.grid_posterior_law}, \code{ConcreteGridDist.embedOfGrid_defect_proj}\\[2pt]
Lifted cubic lower bound (\S5.1) & \code{CubicLowerBound} (+ Frontier \code{DagLifting}) & \code{CubicLowerBound.cubic_lifted_search_lower_bound}\\[2pt]
Screening, projection, bucket coupling, good grid (\S\S6--9.1) & \code{Frozen}, \code{Refit}, \code{ScaleRefit}, \code{BucketCoupling}, \code{ProjectionMotion}, \code{GoodGrid}, \code{PivotCount}, \code{HostGoodLoad}, \code{HostGoodScreen}, \code{HostGoodPivot}, \code{HostGoodExists} & \code{HostGoodExists.superpoly_unary_reslp_lower_bound_of_spectral}, \code{HostGoodExists.superpoly_unary_reslp_lower_bound}\\[2pt]
Line machine, recovery, DAG compilation (\S\S9.2--9.3) & \code{DynamicWatch}, \code{WatchCost}, \code{CompileDag}, \code{SuperpolyResLP}, \code{RefutationNorm}, \code{ScreenMachine}, \code{HostTrace}--\code{HostHeadline} & \code{HostHeadline.superpoly_unary_reslp_of_good_grid}, \code{SuperpolyResLP.compile_triangleDag_unbounded}\\[2pt]
General edge expanders, transfers, completeness (\S1) & \code{HostEdgeExpander}, \code{ResCP}, \code{MPPCR}, \code{HostTransfer}, \code{ResLPComplete} & \code{HostEdgeExpander.superpoly_unary_reslp_lower_bound_of_edgeExpander}, \code{HostEdgeExpander.superpoly_unary_reslp_lower_bound_of_expanders}, \code{HostTransfer.superpoly_unary_rescp_lower_bound_of_edgeExpander}, \code{HostTransfer.superpoly_unary_mppcr_lower_bound_of_edgeExpander}, \code{ResLPComplete.exists_refutation_formula}\\
\bottomrule\end{tabularx}}\par

\subsect{Fixes to two earlier vacuous helper declarations}

An audit of the development identified two vacuous helper declarations outside the main headline proof chain, both fixed in the published 49-module artifact:
{\raggedright\begin{enumerate}
\item \textbf{Single-vertex boundary fibre (\code{PosteriorLaw} Part~3 and \code{ConcreteGridDist.grid_posterior_law}):} During upstream review of CSLib Frontier PR~\#27125, an earlier standalone draft of these helpers stated a fibre with a single-vertex boundary $\mathbf1_{r_H}$, which is empty on every finite graph by the handshake lemma (though the main headline chain worked directly over the nonempty cycle space \code{HostBundles.fibre H_H (fun _ => false)}). Both modules are migrated here to the non-vacuous cycle-space formulation (\code{card_cycle_shift_eq}, \code{wordLik}, \code{posterior_labels_uniform}, and \code{grid_posterior_law} directly on \code{wordOfGrid}), with explicit non-vacuity witnesses showing positive likelihood and \code{ResLPComplete.exists_refutation_formula} certifying that every substituted Tseitin formula has a $\mathrm{Res}(\mathrm{LP}^*)$ refutation.
\item \textbf{Universal premise-count field (\code{maxPremises}):} An earlier conditional wrapper (\code{CompileDag.LinePlan}, \code{GoodGrid.GoodGridCert}, and the unimported file \code{Assembly.lean}) quantified universally over every \code{.add} witness of the \code{Prop}-valued step relation, which padded zero-weight witnesses violate. The actual end-to-end compiler \code{SuperpolyResLP.compile_triangleDag_unbounded} had already replaced \code{maxPremises} by \code{RefutationNorm.NormStep} (discharged unconditionally via \code{RefutationNorm.normalize_refutation}), and the unused legacy \code{maxPremises} wrappers are removed from the published artifact so that every module lies in the non-vacuous dependency cone of the headline theorems.
\end{enumerate}}

\subsect{Trust boundary}

Lean's kernel verifies all proof steps from the stated definitions using only the three standard axioms. Independent human review is therefore concentrated on verifying that the formal definitions match Section~1:
\begin{itemize}
\item the graph, incidence, edge-cut, and Tseitin substitution definitions (\code{Multigraph}, \code{ResLP.Tseitin.formula}, \code{Index.copies}), and the $\mathrm{Res}(\mathrm{LP}^*)$ proof system and unary size (\code{ResLP.Step}, \code{ResLP.Refutation}, \code{ResLP.unary}) in CSLib Frontier;
\item the client definitions of $\mathrm{Res}(\mathrm{CP}^*)$ (\code{ResCP.Step}, \code{ResCP.Refutation}) and MP-PCR (\code{MPPCR.Step}, \code{MPPCR.Contradictory}, \code{MPPCR.Refutation}, \code{MPPCR.size}), whose soundness is additionally sanity-checked by \code{ResCP.Refutation.not_satisfiable} and \code{MPPCR.Refutation.not_satisfiable}.
\end{itemize}

\subsect{AI assistance disclosure}

AI systems (OpenAI Codex, Anthropic Claude, and Google Antigravity) were used extensively to assist in developing the proof architecture, writing and debugging the 49-module Lean~4 formalization, applying the non-vacuity fixes, and drafting and editing this manuscript. The author checked the problem formulation, main theorem statements, scope disclaimers, and formalization trust boundary; step-by-step verification of the detailed proofs relies on Lean~4's kernel rather than manual line-by-line human checking.

\subsect{References}

{\raggedright\begin{itemize}
\item William Bergamo, \href{https://hexagonmath.org/pdf/2612.10415v2\#page=23}{Monotone circuits for clique and approximate matching}, version~2, Section~7, Theorem~7.1 (2026).
\item Edward A.\ Hirsch and Dmitrii Sluch, \href{https://arxiv.org/abs/2612.38111}{Eliminating rounding and tropical resolution}, Sections~2.1--2.3 and Theorem~4.4 (2026).
\item CSLib Frontier, \href{https://github.com/cslib-community/cslib-frontier/commit/c99eec25387a0f2c364fcc951040001c20112d1d}{commit \code{c99eec25387a}}: \code{ResLP/IndexSearch.lean}, \code{ResLP/Tseitin.lean}, \code{Computability/Communication/Lifting/DagLifting}, \code{Probability/NearEquality}, and \code{Expander/RotationMap}.
\end{itemize}}
\end{document}